\documentclass[10pt,letterpaper,twoside]{article}
\usepackage[letterpaper,textwidth=6.50in,textheight=9.00in,centering,headheight=14pt,headsep=10pt]{geometry}
\usepackage{times,amsmath,amssymb,amsthm,booktabs,fancyhdr}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Monotonicity in Symmetric Rendezvous Search},
 pdfauthor={Yunpeng Li},
 pdfsubject={Monotonicity of the optimal expected meeting time on complete graphs},
 pdfkeywords={symmetric rendezvous search, search games, complete graphs, random permutations, monotonicity}}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\parindent}%
  {2.5ex plus .5ex minus .3ex}{-1.05em}{\normalfont\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\parindent}%
  {2.0ex plus .4ex minus .2ex}{-.9em}{\normalfont\bfseries}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}

\makeatother
\newtheoremstyle{mor}{6pt plus 2pt minus 1pt}{5pt plus 1pt}{\itshape}{\parindent}
 {\normalfont\scshape}{.}{.8em}{\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}
\theoremstyle{mor}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\pf}{\par\smallskip\indent{\scshape Proof.}\quad\ignorespaces}
\newcommand{\q}{\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}\par\smallskip}
\newcommand{\E}{E}
\newcommand{\Prob}{P}
\newcommand{\om}{\omega}
\newcommand{\one}{\mathbf 1}
\newcommand{\ee}{\mathrm e}

\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{firstpage}
\begin{center}
{\fontsize{17}{20}\selectfont\bfseries Monotonicity in Symmetric Rendezvous Search\par}
\smallskip
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
{\large Yunpeng Li\footnote{The Chinese University of Hong Kong, Shenzhen. \href{mailto:liyunpeng@cuhk.edu.cn}{\texttt{liyunpeng@cuhk.edu.cn}}.}\par}
\end{center}
\setcounter{footnote}{0}
\smallskip
\begingroup
\leftskip=.25in \rightskip=.25in \small
\noindent
Two players start at different locations on a complete graph. At each step they may stay or move to any other location. They have no common labelling and independently follow the same randomized strategy. We prove that for every $n\ge 2$ the minimum expected time to meet increases by more than $1/15$ when the number of locations increases from $n$ to $n+1$. The same bound holds if the initial visit counts as day one and the players may meet on that day. This settles the monotonicity conjecture of Anderson and Weber. For distinct starts, if we truncate the meeting time at $k+1$ steps, the increase in the minimum expectation is at least $1/[n(n+1)]$ for every $k\ge 1$, with equality precisely for $k=1$. Identifying two locations can prevent a meeting that was certain on the larger graph. We count permutations to bound this loss and show that the savings on earlier visits more than compensate for it.
\par
\endgroup
\section{Symmetric rendezvous search on \texorpdfstring{$n$}{n} locations}\label{intro}
Two players have agreed how to search for one another at four locations. Shortly before they start, they learn that there are only three. Should they be pleased? It seems clear that fewer locations ought to make their task easier. But how should they use their agreement for four locations when there are only three?

The players start at different locations. At each step they move simultaneously. Each may stay or go to any other location, and can recognize a location on returning to it. They have no common labelling, cannot communicate and must use the same strategy. They randomize independently and may remember all their own moves and random choices.

Let $T$ be the step at which the players meet. Following Weber \cite{weber}, we denote the least possible value of $\E T$ by $\om$, and call it the \emph{rendezvous value}. We write $\om(n)$ when we wish to specify the number of locations. If one player could be told to wait and the other to search, the latter could visit the other $n-1$ locations in random order and they would meet in an expected $n/2$ steps. For any fixed pair of planned strings, the probability of a match at a specified step is at most $1/(n-1)$ under the random labelling described in \S\ref{matrix}. The union bound gives $\Prob(T\le j)\le j/(n-1)$. Summing the resulting lower bounds on $\Prob(T>j)$ from $j=0$ to $n-2$ shows that even with assigned roles one cannot do better. If both players choose independently and uniformly from all $n$ locations at each step, the expected time is $n$. Thus
\begin{equation}\label{elementary}
                         n/2\le\om(n)\le n .
\end{equation}

In the strategy of Anderson and Weber \cite{aw}, which we call AW, each player waits at the initial location for $n-1$ steps with probability $p$ and tours the other $n-1$ locations in random order with probability $1-p$. Each new block of $n-1$ steps uses a fresh decision and a fresh tour order. On three locations, taking $p=1/3$ gives $\E T=5/2$. Weber \cite{weber} proved that this is optimal.

Anderson and Weber \cite[\S5, conjecture~(1), p.~851]{aw} conjectured that the minimum expected number of visits increases with the number of locations, counting the initial visit and allowing an immediate meeting. Weber \cite[closing paragraph]{weber} asked the same question for players starting at different locations. We prove the latter assertion in Theorem~\ref{main} and deduce the former in Corollary~\ref{cor}.

One might try to settle the question by finding an optimal strategy for each $n$. The values on two and three locations are $2$ and $5/2$, respectively, but even the value on four locations is not known exactly. See Du \cite{du} and Jandhyala \cite{four} for bounds. Cembrano, Fischer and Klimm \cite{cfk} have shown that AW can be improved upon for every $n\ge4$. It can also be improved upon asymptotically \cite{cfk2,du}.

Let us return to the agreement for four locations. Each player might give two of the four names to one location and follow the original instructions. If the players could arrange that the location with two names was the same for both of them, the comparison would be easy. But even if both give two names to their initial locations, they have given them to \emph{different} locations. We shall let each player choose a pair of names at random. The question is how long to persist with this arrangement.

\section{The monotonicity theorem}\label{statement}
As in \cite{weber}, let $\om_k$ denote the minimum of
\begin{equation}\label{trunc}
 \E[\min\{T,k+1\}]=\sum_{i=0}^k\Prob(T>i).
\end{equation}
Thus $\om_0(n)=1$. It is instructive to calculate $\om_1(n)$. Suppose each player stays at the initial location on the first step with probability $p$. The probability of meeting on this step is
\[
 \frac{2p(1-p)}{n-1}+\frac{(n-2)(1-p)^2}{(n-1)^2}
       =\frac1n-\frac{n}{(n-1)^2}\left(p-\frac1n\right)^2 .
\]
It follows that $\om_1(n)=2-1/n$. Our result is that, however many further terms we include in \eqref{trunc}, the difference between the two minima is at least as great as it is when we include just the first two.

\begin{theorem}\label{main}
For $n\ge2$ and $k\ge1$,
\begin{align}
 \om_k(n+1)-\om_k(n)&\ge\frac{1}{n(n+1)},\label{finite}\\
 \om(n+1)-\om(n)&>\frac1{15}.\label{infinite}
\end{align}
There is equality in \eqref{finite} for $k=1$. For $k\ge2$ the difference in \eqref{finite} is strictly greater than $16/[15n(n+1)]$.
\end{theorem}

The comparison of two and three locations follows at once from Weber's Theorem~2.1 \cite{weber}. For $k=0,1,2,3$ his values of $\om_k(3)$ are $1,5/3,2,20/9$, and $\om(3)=5/2$. On two locations the players miss through $j$ steps exactly when their two strings of stay and move decisions agree through $j$. The sum of squares of the $2^j$ prefix probabilities is at least $2^{-j}$, attained simultaneously for all $j$ by fair independent choices. Hence $\om_k(2)=2-2^{-k}$ and $\om(2)=2$. For $k=2$ the difference is at least $1/4$ and for $k\ge3$ it is at least $2/9$. We may therefore suppose that $n\ge3$ in proving the theorem.

\subsection{The matrix \texorpdfstring{$M_k$}{M k}}\label{matrix}
Each player calls the initial location 0 and numbers the others $1,\ldots,n-1$ in a uniformly random order. A pure plan for the first $k$ steps is a string $x=x_1\cdots x_k$ over $\{0,\ldots,n-1\}$, with $x_0=0$ understood. Thus $012$ means waiting for one step and then visiting two different locations other than the initial one. Until a meeting, the only news either player receives about the other is that they have failed to meet. Each can therefore sample at the outset the string of moves that would be made on continued failure. This allows arbitrary private memory. The players draw their strings independently from the same law, independently of the labellings.

Let $p$ be the column vector of probabilities of the $n^k$ strings, and let $\Delta_k$ be the simplex of such vectors. The numbering of the second player is related to that of the first by a uniformly random permutation $\pi$ subject to $\pi(0)\ne0$. If $B^\pi$ is the $n\times n$ matrix with $ij$ entry $\one_{\{\pi(i)\ne j\}}$, and $J_j$ is the $n^j\times n^j$ matrix of ones, put
\begin{equation}\label{matrixeq}
 M_k(n)=\E\left[\left.\sum_{i=0}^k(B^\pi)^{\otimes i}\otimes J_{k-i}\ \right|\ \pi(0)\ne0\right],
 \qquad \om_k(n)=\min_{p\in\Delta_k}p^\top M_k(n)p .
\end{equation}
Here $J_0=(1)$ and the zeroth tensor power is $(1)$. To see \eqref{matrixeq}, look at the $xy$ entry of the $i$th summand. It is 1 if the players have missed one another for $i$ steps, and 0 otherwise. It is important that the same permutation occurs in all the factors. The matrix is symmetric since $\pi$ and $\pi^{-1}$ have the same distribution. The minimum exists by compactness. For the infinite game take a sequence of laws with means decreasing to the infimum. A diagonal subsequence converges on all finite prefixes, giving consistent finite distributions and hence a law on infinite strings. Each truncated mean under that law is at most the infimum of the full means. Monotone convergence proves attainment.

For example, on three locations $M_1$ is
\[
 \begin{pmatrix}
  2&3/2&3/2\\
  3/2&7/4&7/4\\
  3/2&7/4&7/4
 \end{pmatrix}.
\]
Indeed, given $\pi(0)\ne0$, the chance that $\pi(i)=j$ is $1/4$ when $i,j\ne0$. This explains the four entries $7/4$. Here we have averaged over the private labellings. Weber's calculation on three locations also considers the game in which the players have a common sense of clockwise orientation.

\subsection{Counting the initial visit}\label{visits}
It will often be easier to include the initial locations in the strings and to use all $n!$ permutations. Call the initial visit day 1 and let $\tau$ be the day of the first meeting in this experiment. Write $\mu_h(n)$ and $\mu(n)$ for the minima of $\E[\min\{\tau,h\}]$ and $\E\tau$. The probability of missing on the first day is $u_n=1-1/n$, whatever the two strings. Conditioning on this miss therefore leaves their joint distribution unchanged. Give each player's first location the name 0. For every fixed pair of strings, the relative permutation in the new names, conditional on the miss, is uniform subject to $\pi(0)\ne0$. We have precisely the original game, with $T=\tau-1$. Conversely we can play any strategy for the original game following the first miss. Consequently
\begin{equation}\label{normal}
 \mu_{k+2}(n)=1+u_n\om_k(n),\qquad \mu(n)=1+u_n\om(n).
\end{equation}
The first identity holds for corresponding strategies before minimizing. In particular, if $q_t=\Prob(\tau>t)$, the cost in \eqref{trunc} is $(q_1+\cdots+q_{k+1})/u_n$. This accounts for the shift of one in our subscripts.

\begin{corollary}\label{cor}
For $n\ge2$ we have $\mu_2(n+1)-\mu_2(n)=1/[n(n+1)]$. For $h\ge3$,
\[
 \mu_h(n+1)-\mu_h(n)\ge
 \frac{3-1/n-1/(n+1)}{n(n+1)},
\]
with equality precisely for $h=3$. Also $\mu(n+1)-\mu(n)>1/15$.
\end{corollary}
\pf
Put $N=n+1$. Subtracting in \eqref{normal} gives
\begin{equation}\label{diff}
 \mu_{k+2}(N)-\mu_{k+2}(n)=
 \frac nN\bigl[\om_k(N)-\om_k(n)\bigr]+\frac{\om_k(n)}{nN}.
\end{equation}
For $k\ge1$ use $\om_k(n)\ge\om_1(n)=2-1/n$ and \eqref{finite}, which is strict for $k\ge2$. For the infinite horizon the corresponding right side is greater than $n/(15N)+1/(2N)>1/15$ by \eqref{infinite} and \eqref{elementary}.\q
\section{What happens if two locations are identified?}\label{merge}
There is an instructive case in which we can give a very short proof of monotonicity. Suppose for the moment that we wish to compare $n$ locations with $N=an$ locations for an integer $a\ge2$. Let each player distribute the $N$ names at random amongst the $n$ locations, giving $a$ names to each. Each then follows the strategy for $N$ locations.

Here is Du's argument \cite[Theorem~7.1]{du} for why this works. In physical coordinates, make the first assignment $f$ uniformly at random and the second assignment $f\circ\pi^{-1}$, where $\pi$ is the uniform permutation of the $N$ names. Given $f$, the second assignment is uniform amongst all assignments with $a$ names at each location. Thus we have made the two assignments independently, and yet every meeting in the game on $N$ locations is preserved. Given a first miss in that game, the probability that it is still a miss is $(N-a)/(N-1)$, irrespective of the strings and of $\pi$. A miss on the smaller graph implies a miss on the larger one. Since the factor $(N-a)/(N-1)$ is constant, conditioning on the former gives the same law of the original strings and permutation as conditioning on the latter. This proves the comparison for distinct starts as well.

Why can we not do the same with $N=n+1$? The assignment $f\circ\pi^{-1}$ gives two names to just the location to which $f$ gives two names. Under independent assignments the two such locations would agree with probability only $1/n$.

There is a second easy comparison if we count only a few visits. In computing $\mu_h(N)$ we need strings of length $h-1$. If $h\le n+1$, each player can discard unused names until $n$ remain \cite[Theorem~7.2]{du}. To discard a row and a column of a permutation, remove the edge between them if there is one, and otherwise join their two former partners. The result is uniform, since a permutation on $j-1$ letters can be extended in just $j$ ways, by joining the new pair or by inserting it into one of the $j-1$ edges. Every previous match of retained names survives.

In fact, for $N=n+1$ we can go as far as $h=2N$. Each string then has a name used at most once. Discard an unused name if possible, and otherwise one used just once, replacing the latter visit by a uniform choice from the remaining names. Each player does this privately. Up to any given day there are $d=0,1$ or 2 days involving a discarded name, with a day common to both players counted once. For instance, at $h=n+2$ a replacement is needed only by a player whose string uses all $N$ names. Fix both strings before exposing the relative permutation. Given a reduced permutation which avoids meetings on all the other days, the chance of missing on these $d$ days is $(1-1/n)^d$. Of the $N$ ways of extending this permutation, at most $d$ give a meeting, since each of the $d$ tests excludes at most one extension. As
\[
             (1-1/n)^d\le1-d/N,\qquad d=0,1,2,
\]
we have proved $\mu_h(n)\le\mu_h(N)$ in this case. The term for the first day alone saves $1/n-1/N$ if $h\ge2$.

For the general comparison let each player choose two of the $N=n+1$ names at random and identify them, keeping to this choice throughout. It is useful to see just how this can go wrong. Consider the following two strings on four locations, including the initial visits,
\begin{equation}\label{example}
 \begin{array}{c|cccccc}
 \text{day}&1&2&3&4&5&6\\ \hline
 \text{player 1}&0&0&0&1&1&1\\
 \text{player 2}&0&1&2&0&1&2 .
 \end{array}
\end{equation}
The second player has visited three locations while the first waits at 0, and the same three while he waits at 1. They must have met. But suppose the first player identifies 0 and 1 and the second identifies two of 0, 1 and 2. The first player now waits at one location and the second visits only two. The chance of no meeting in the smaller game is
\[
                 \frac16\cdot\frac36\cdot\frac13=\frac1{36}.
\]
If the first player had kept the two names distinct, two different locations would each have been tested against the same set of at least two of the three locations. Keeping all three names of the second player distinct would test every location against the first wait. These are therefore the only circumstances in which they can miss. Repeating the strings would repeat the difficulty indefinitely.

Let us calculate what has been gained or lost up to a given day. Mark a square $(i,j)$ of an $N$ by $N$ array if on some day the two players have visited $i$ and $j$, respectively. Denote the set of marked squares by $F$ and put $m=|F|$. A permutation $\pi$ has a \emph{hit} in row $i$ if $(i,\pi(i))\in F$. Denote by $P$ the probability that a uniform permutation has no hits, and by $Q$ the corresponding probability of no meeting on the $n$ locations, averaging also over the two independent choices of names to be identified. Put
\begin{equation}\label{gain}
 b=1-1/N,\qquad u=1-1/n,\qquad D=n(n^2-1),\qquad
 g(F)=D\left(\frac P b-\frac Q u\right).
\end{equation}
For fixed strings, $g(F)/D$ is the saving in one term of \eqref{trunc}. The factor $D$ is chosen to make the answer particularly simple when all the marks are in a single row. For $1\le m<N$ we then have
\[
 P=1-m/N,\qquad Q=1-\frac mn+\frac1n\frac{\binom m2}{\binom N2},
 \qquad g(F)=(m-1)(N-m).
\]
The second player loses one of the $m$ distinct visits precisely when the two identified names are both among the $m$. For these values of $m$ the single row gives the least possible saving.

\begin{lemma}\label{boardlemma}
Let $n\ge3$ and $N=n+1$. The following bounds hold for any set $F$ of $m$ marked squares.
\begin{align}
 g(F)&\ge (m-1)(N-m) &&(1\le m\le n),\label{early}\\
 g(F)&\ge \{(n+N-m)m-N\}P\ge0 &&(N\le m<2n).\label{middle}
\end{align}
If $N\le m<2n$ and no row or column is completely marked, then
\begin{equation}\label{twoextra}
                   P\ge\frac{2n-m}{Nn}.
\end{equation}
For $m\ge2n$ put $H_0=\lfloor n^2/4\rfloor$ and $c_m=\max\{2,(m-n)/n\}$. Then
\begin{equation}\label{late}
                  g(F)\ge-\ell_m,\qquad \ell_m=\frac{H_0 c_m}{H_0+c_m}.
\end{equation}
\end{lemma}

We shall give the proof in \S\ref{counting}. Notice that $2n$ is just the right place for a loss first to occur. In \eqref{example} we have $2n=6$. More generally one can mark the same $n$ columns in each of two rows. The players must meet on $N$ locations, but can miss on $n$.

There is a matrix interpretation of the lemma. Let $C_k$ have in column $x$ the distribution of the $k$-step string obtained from $x$ by the identification, renumbering the initial location 0. If $F_t$ is the set of marks made by the first $t$ visits of $0x$ and $0y$, then
\begin{equation}\label{matrixgain}
 \left[M_k(N)-C_k^\top M_k(n) C_k\right]_{xy}
                  =\frac1D\sum_{t=1}^{k+1} g(F_t).
\end{equation}
The two occurrences of $C_k$ express independence. Here and throughout, the private renumbering after an identification is independent on each side, subject to giving the starting location label 0. The set $F_t$ is used only for the analysis of a fixed pair of strings. Neither player observes this set or needs to know its size. The initial miss has probability $u$ for every pair of transformed strings, so conditioning on it does not bias either identification. For $k$ sufficiently large the matrix in \eqref{matrixgain} has negative entries, as is seen by repeating the $2\times n$ rectangle described above. Once all its marks have appeared, every repetition contributes further negative terms. We shall need the comparison only up to a deterministic horizon.
\section{Proof of Theorem 2.1}\label{proof}
How far need we carry out the comparison? Suppose the players have played for $t$ days and have so far failed to meet. They can simply begin again, taking the locations at which they now find themselves to be their initial locations. This elementary observation will enable us to stop the comparison quite early.

\subsection{Beginning again}\label{restart}
Consider any strategy on $n$ locations and write $q_t=\Prob(\tau>t)$ and $S_t=q_1+\cdots+q_t$, with $S_0=0$. We claim that
\begin{equation}\label{restartformula}
 u\om(n)\le S_{t-1}+\om(n)q_t,\qquad
 S_t\ge u\om(n)\left[1-\left(1-\frac1{\om(n)}\right)^t\right].
\end{equation}
For the first inequality, fix $t$ in advance. On a miss at the end of day $t$, each player assigns the name 0 to the current location, gives fresh random names to all the others, and plays an optimal strategy for distinct initial locations. For every fixed pair of distinct locations, this gives the required relative labelling, whatever the players may have learnt from their previous failures. The resulting expected meeting day is $1+S_{t-1}+\om(n)q_t$, and cannot be less than $1+u\om(n)$. One may equally well use a strategy within $\epsilon$ of the infimum and let $\epsilon$ tend to zero. Rearranging gives $S_t\ge u+(1-1/\om(n))S_{t-1}$, proving the second inequality by iteration. In particular,
\begin{equation}\label{geometric}
 0\le\om(n)-\om_k(n)\le
 \om(n)\left(1-\frac1{\om(n)}\right)^{k+1}.
\end{equation}
For this we take $t=k+1$ and minimize $S_t/u$. Every strategy for the finite game can be continued indefinitely. Jandhyala \cite[p.~1]{four} credits Long with a related geometric estimate for the first-visit convention.

\subsection{The saving up to day \texorpdfstring{$s$}{s}}
Take a deterministic day $s\ge 2n$, depending only on $n$, to be chosen shortly. For a pair of strings let $m_t=|F_t|$. Starting at 1, $m_t$ increases by at most one each day. Thus in reaching $n$ it must earn, by \eqref{early}, a saving of at least
\begin{equation}\label{sixth}
 \frac1D\sum_{j=1}^n(j-1)(N-j)=\frac16.
\end{equation}
This calculation explains why we keep track of the number of different pairs of locations visited. Each new pair brings us one term nearer to the sum in \eqref{sixth}.

How much of this $1/6$ can we lose? If a row or a column is ever completely marked we can lose nothing subsequently, since a meeting is then certain under either arrangement. Thus, before any loss we must pass through each size from $N$ to $2n-1$ without completing a row or column. By \eqref{middle} and \eqref{twoextra} we will have made an additional saving of at least $B_n/D$, where
\begin{equation}\label{bonus}
 B_n=\sum_{m=N}^{2n-1}\frac{\{(2n+1-m)m-N\}(2n-m)}{Nn}
            =\frac{(n-1)(5n-4)}{12}.
\end{equation}
The numbers $\ell_m$ of \eqref{late} are nondecreasing. Put
\begin{equation}\label{G}
 L=\sum_{t=2n}^s\ell_t,\qquad G=\frac D6-(L-B_n)^+,\qquad a^+=\max\{a,0\}.
\end{equation}
For any $v\le s$ we have therefore proved
\begin{equation}\label{vsum}
 \sum_{t=1}^v g(F_t)\ \ge\
 \begin{cases}
 G,&m_v\ge n,\\
 0,&m_v<n .
 \end{cases}
\end{equation}
Indeed, if there is no loss we need only \eqref{sixth}, and if there is a loss its total on the scale of $g$ is at most $L$, since $m_t\le t$ even when a mark is repeated.

For each $n$ we shall choose $s$ and an upper bound $K$ on $\om(n)$ such that
\begin{equation}\label{tests}
 G\ge\frac{2D}{15},\qquad G\ge\frac{23}{6}\quad(n=3),\qquad
 \frac GD-K(1-1/K)^s>\max\left\{\frac1{15},\frac{16}{15nN}\right\}.
\end{equation}
Let us first see why this suffices.

\subsection{The case \texorpdfstring{$k\ge s$}{k at least s}}
Suppose that after $s$ days we have still not marked $n$ squares. We can obtain all the missing terms in \eqref{sixth} by allowing the players on $N$ locations just \emph{one more day}. Write $P_t$ and $Q_t$ for the probabilities $P$ and $Q$ for $F_t$. There are at most $m_s+1$ marks on day $s+1$. By the union bound and $(j-1)(N-j)\le n^2/4$, if $m_s<n$ then
\[
 \frac D b P_{s+1}\ge(n^2-1)(n-m_s)
       \ge\sum_{j=m_s+1}^n(j-1)(N-j).
\]
Combining this with \eqref{vsum} for $m_s\ge n$, and with \eqref{early} otherwise, gives for every pair of strings
\[
                 \frac1b\sum_{t=1}^{s+1}P_t
                 -\frac1u\sum_{t=1}^s Q_t\ge\frac GD .
\]
Let both players choose their strings independently according to a strategy attaining $\om_s(N)$. On taking expectations the first sum, including its factor $1/b$, is exactly $\om_s(N)$. The second is at least $\om_{s-1}(n)$ since we have specified an admissible strategy on $n$ locations. Consequently
\begin{equation}\label{long}
 \om_k(N)\ge\om_s(N)\ge\om_{s-1}(n)+G/D
       \ge\om(n)+G/D-K(1-1/K)^s .
\end{equation}
In the last step we used \eqref{geometric} and the fact that $x(1-1/x)^s$ is increasing for $x\ge1$. Since $\om(N)\ge\om_k(N)$ and $\om(n)\ge\om_k(n)$, \eqref{long} and \eqref{tests} prove both \eqref{infinite} and the stronger finite bound for $k\ge s$.

\subsection{The case \texorpdfstring{$1\le k<s$}{k less than s}}
We have already dealt with $k=1$. For $2\le k<s$, put $v=k+1$, $M=\min\{2(n-1),G\}$, and write
\[
 A=\sum_{j=0}^{v-1}\min\{j/n,1\},\qquad Z=\sum_{t=1}^v (1-P_t/b).
\]
For fixed strings, $Z$ is the sum of the probabilities of having met by the successive days, conditional on the initial miss. Each subsequent test has probability at most $1/n$ of success under this conditioning. Thus $Z\le A$ by the union bound. We claim
\begin{equation}\label{short}
                \sum_{t=1}^v g(F_t)\ge M Z/A .
\end{equation}
If $m_v\ge n$, this follows from \eqref{vsum}. Otherwise all gains are nonnegative. If we place a second mark by day $v-1$, the gain on that day and the next is at least $n-1$ each time, by \eqref{early} for $m=2,3$. If we place it only on the last day, $Z\le1/n$ and $A\ge3/n$, while the last gain is at least $n-1$. If we never place a second mark both sides vanish.

Choose an optimal law for $\om_k(N)$. Comparison with independent uniform visits gives
\[
 \E Z=v-\om_k(N)\ge\sum_{j=0}^{v-1}(1-b^j)>(1-b^n)A .
\]
Indeed $1-b^j$ is strictly concave in $j$ on $[0,n]$, with strict improvement over the chord at $j=1$, and is increasing thereafter. The two independent identifications give a common law on $n$ locations with cost at least $\om_k(n)$. Thus \eqref{matrixgain} and \eqref{short} give
\[
           \om_k(N)-\om_k(n)\ge\frac1D\E\sum_{t=1}^{v}g(F_t)\ge\frac{M\E Z}{DA}>\frac{M(1-b^n)}{D}.
\]
By \eqref{tests}, $M\ge23/6$ for $n=3$ and $M=2(n-1)$ for $n\ge4$, since $D=nN(n-1)$. Also $1-b^n\ge37/64$ because $(1+1/n)^n$ increases with $n$. Substitution gives the asserted strict bound $16/(15nN)$ in both cases.

\subsection{How to choose \texorpdfstring{$s$}{s}}
We take $s=2n-1+H_0$, $K=5/2$ for $n=3$ and $K=6n/7$ for $n\ge4$. The bound for $n=3$ follows from Weber \cite{weber}. For $n\ge4$ we use AW with $p=1/3$, choosing the roles and the tour orders afresh in every block. If both players tour, the probability that they have failed to meet after $j$ steps of the tour is
\begin{equation}\label{tour}
 w_j=\frac1u\sum_{i=0}^{j+1}(-1)^i\binom{j+1}{i}\frac1{(n)_i},
 \qquad (n)_i=n!/(n-i)!,\quad 0\le j\le n-1.
\end{equation}
To see this, include the initial pair among the $j+1$ pairs of a tour and use inclusion-exclusion, dividing by $u$ to condition on the initial miss. If just one tours, they meet in an expected $n/2$ steps. If both wait, they spend $n-1$ steps and fail to meet. The probability of needing another block is therefore $p^2+(1-p)^2w_{n-1}$. For each fixed pair of distinct initial locations the calculation is the same in every block. Hence, summing over the possible numbers of blocks,
\begin{equation}\label{aw}
 \om(n)\le
 \frac{p^2(n-1)+p(1-p)n+(1-p)^2\sum_{j=0}^{n-2}w_j}
      {1-p^2-(1-p)^2w_{n-1}} .
\end{equation}

With $d_n=\sum_{i=0}^n(-1)^i/i!$ and $\epsilon_n=(-1)^n/n!$, summing \eqref{tour} by columns and using $\sum_{j=0}^{n-1}\binom ji=\binom n{i+1}$ gives
\[
 u w_{n-1}=d_n,\qquad u\sum_{j=0}^{n-2}w_j=n-(n+2)d_n+\epsilon_n .
\]
On substitution in \eqref{aw} with $p=1/3$, the upper bound $6n/7$ for $n\ge4$ reduces to $n+20+7/n+28\epsilon_n\le(4n+56)d_n$. At $n=4$ this reads $323/12\le27$. For $n\ge5$ use $d_n\ge11/30$ and $\epsilon_n\le1/120$. These bounds suffice already at $n=5$ and the resulting margin increases with $n$.

For $n=3,4,5,6$ use $L\le H_0\ell_s=H_0^2c_s/(H_0+c_s)$. The following are direct substitutions, with only the last column rounded down.
\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
$n$ & $s$ & Upper bound on $L$ & Lower bound on $G$ & Lower bound on $G/D-K(1-1/K)^s$\\ \midrule
3&7&2&$23/6$&.089738\\
4&11&$16/3$&$26/3$&.067224\\
5&15&9&18&.070361\\
6&20&$567/34$&$1487/51$&.070747\\ \bottomrule
\end{tabular}
\end{center}
In particular $G/D\ge2/15$ in all four rows, and the first row exceeds $4/45$ in the last column, as required for $n=3$.
For $n\ge7$, sum $c_m=2+(m-3n)^+/n$ in place of $\ell_m$. Using $H_0\le n^2/4$ gives
\[
 L-B_n\le2H_0+\frac{(H_0-n-1)(H_0-n)}{2n}-B_n
 \le\frac{n^3}{32}-\frac{n^2}6+\frac{9n}8+\frac16\le\frac D{30}.
\]
The difference between $D/30$ and the preceding polynomial, multiplied by $480$, is $n^3+80n^2-556n-80$, positive and increasing from 7. Convexity of $1/x$ on $[K-1,K]$ gives $\log(K/(K-1))\ge1/(K-1/2)$. Since $s\ge n^2/4+2n-5/4\ge (K-1/2)(7n/24+5/2)$, $K(1-1/K)^s$ is at most $(6n/7)\ee^{-7n/24-5/2}\le6\ee^{-109/24}<1/15$. Thus $G/D\ge2/15$. The exponential bound uses $\exp(109/24)>90$, for instance by summing through degree ten. Here $x\exp(-7x/24)$ decreases for $x\ge7$. This proves \eqref{tests} and completes the proof of Theorem~\ref{main}, subject to Lemma~\ref{boardlemma}.\q

\section{Proof of Lemma 3.1}\label{counting}
A meeting which is spoilt by identifying two names must be of a rather particular sort. We begin by explaining why it is the permutations which have just one hit that give us trouble.

\subsection{Removing a hit}
Let $d_i$ and $e_j$ be the numbers of marks in row $i$ and column $j$. Let $H$ count the hits made by a uniform permutation $\pi$ on the $N$ letters, put $P_a=\Prob(H=a)$, so that $P_0=P$, and write $E_a Z=E[Z\one_{\{H=a\}}]$. Thus $E_a$ includes the factor $P_a$.

We can calculate $Q$ as follows. Pick a row $i$ at random and delete this row and column $\pi(i)$. Attach each deleted name, independently, to a name chosen at random from the remaining $n$ names on its side. To see that this gives the right distribution, observe that the probability of deleting any specified row and column is $1/N^2$, and, given these, the remaining permutation is uniform. We have thus made two independent identifications. It is only in doing the calculation that we use $\pi$.

If $H\ge2$ at least one hit must remain. If $H=0$ and we delete row $i$, there are $(n-d_i)(n-e_{\pi(i)})$ choices of the two attachments which still give no hit. Suppose now that $H=1$ and the hit is at $(i,j)$. We must delete row $i$ and column $j$. Let
\[
 I=\{h:(h,j)\notin F\},\quad J=\{l:(i,l)\notin F\},\quad
 x=|J|=N-d_i,\quad y=|I|=N-e_j,\quad r=|\pi(I)\cap J|.
\]
Attach row $i$ to row $a$ and column $j$ to column $\pi(h)$. To avoid the other marks in row $i$ and column $j$ we need $\pi(a)\in J$ and $h\in I$. These give $xy$ choices. Exactly $r$ of them have $a=h$, which restores the hit at $(i,j)$. Thus
\[
 Nn^2Q=E_0\sum_i(n-d_i)(n-e_{\pi(i)})+E_1(xy-r).
\]
On the event of no hits the sum inside $E_0$ is $Nn^2-2nm+\sum_i d_i e_{\pi(i)}$. Substituting in \eqref{gain} gives
\begin{equation}\label{exact}
 g(F)=(2nm-N)P-E_0\sum_i d_i e_{\pi(i)}-E_1(xy-r).
\end{equation}

How many ways are there of changing a permutation with one hit into one with none? Choose $a\in\pi^{-1}(J)$ and $h\in I$. If $a=h$, interchange the images of $i$ and $h$. This always works, and can be done in $r$ ways. Otherwise change the images in just the three rows indicated,
\begin{equation}\label{switch}
 \begin{array}{c|ccc}
             &i&a&h\\ \hline
 \pi         &j&\pi(a)&\pi(h)\\
 \rho        &\pi(a)&\pi(h)&j .
 \end{array}
\end{equation}
The only possible hit of $\rho$ is now at $(a,\pi(h))$. Thus the number of unsuccessful choices is precisely the number $B$ of marks in the rectangle
\[
                        \pi^{-1}(J)\times\pi(I).
\]
This rectangle omits row $i$ and column $j$. There are $W=m+1-d_i-e_j$ marks off these two lines. Since $I$ and $\pi^{-1}(J)$ both omit $i$, their union has size $x+y-r\le n$. Hence
\begin{equation}\label{rect}
              B\le W=m+1-2N+x+y\le m-N+r .
\end{equation}

Now count backwards from a permutation $\rho$ with no hits, specifying also the mark $(i,j)$ at which the hit is to be restored. We know $h=\rho^{-1}(j)$, so that there is at most one inverse interchange. Also, $a\ne i$ and $(a,\rho(i))$ must be unmarked. This leaves at most $n-e_{\rho(i)}$ possible $a$'s, including $a=h$. Each specifies at most one inverse. Summing over marks and dividing by $N!$, we have
\[
 E_1 r\le mP,\qquad E_1(xy-B)\le nmP-E_0\sum_i d_i e_{\pi(i)} .
\]
Using \eqref{exact} we conclude that
\begin{equation}\label{basic}
             g(F)\ge(nm-N)P-E_1(B-r),\qquad E_1r\le mP.
\end{equation}

\subsection{Up to \texorpdfstring{$n$}{n} marks}
By \eqref{rect} and \eqref{basic},
\[
                 g(F)\ge(nm-N)P+(N-m)P_1 .
\]
Since $E H=m/N$, we can write
\[
       P=1-m/N+\sum_{a\ge2}(a-1)P_a,\qquad
       P_1=m/N-\sum_{a\ge2}aP_a.
\]
The constant term on substitution is $(m-1)(N-m)$, just what we require. For $3\le m\le n$ the coefficients $(nm-N)(a-1)-(N-m)a$ are nonnegative. It suffices to check $a=2$, for which we need $(n+2)m\ge3N$.

With one mark we have $g(F)=0$. Two marks in a line have already been dealt with in \S\ref{merge}. For two marks in different rows and columns let $v=2/(Nn)$, the probability of identifying a particular pair of names. Then
\[
 P=1-\frac2N+\frac1{Nn},\qquad
 Q=1-\frac2n+\frac{v^2}n+\frac{(1-v)^2}{n(n-1)}.
\]
The last two terms refer to a double hit, according as both players identify the two names concerned or neither does. This gives $g(F)=n-1+(n-1)/(nN)$, proving \eqref{early}.

\subsection{Fewer than \texorpdfstring{$2n$}{2n} marks}
For $N\le m<2n$ it will suffice, by \eqref{basic}, to prove
\[
                     E_1[(B-r)^+]\le (m-N)mP .
\]
For each permutation with one hit, distribute the quantity $(B-r)^+$ among permutations with no hits obtained by the changes in \eqref{switch} or by interchanges. If $r>0$, share $(B-r)^+$ equally among the $r$ interchanges. If $r=0$ and $B>0$, share $B$ equally among the $xy-B$ successful three-cycles. In this case $x,y\ge1$ and $W\le x+y-2$, so $xy-B\ge(x-1)(y-1)+1$.

Fix a permutation $\rho$ with no hits and the mark $(i,j)$ to be restored. This fixes $I,J,x,y$ and $W$, whereas $B$ and $r$ may vary with the original permutation $\pi$. Put $h=\rho^{-1}(j)$ and $l=\rho(i)$. The possible inverse interchange contributes at most $m-N$ since $(B-r)^+\le m-N$ by \eqref{rect}, which suffices if there is no positive three-cycle contribution. If there is a positive three-cycle contribution, $W\ge1$. In any contributing three-cycle the old assignments were $\pi(a)=l$ and $\pi(h)=\rho(a)$. Since $r=0$, $l\in J$ and $h\in I$, we have
\[
     a\notin I,\qquad \rho(a)\notin J,\qquad \rho(I)\cap J=\varnothing .
\]
Indeed $\pi(a)=l\in J$ excludes $a$ from $I$, while $h\in I$ excludes $\pi(h)=\rho(a)$ from $J$. Only $h$ in $I$ changes its image and its new image is $j\notin J$. Thus $a$ lies outside two disjoint sets $I,\rho^{-1}(J)$, giving at most $z=N-x-y$ choices. Here $z\ge1$ and $W-1+z=m-N$.

If $x,y\ge2$, then $2B\le2(x+y-2)\le xy$. Each three-cycle contributes at most one. Since $W\ge1$ and an interchange has $r\ge1$, its contribution is at most $(W-1)$. Adding the at most $z$ contributions from three-cycles gives at most $m-N$.

If $x=1$, then $J=\{l\}$ and the rectangle for each three-cycle counts marks from the single row $a$. The interchange, if present, uses row $h$. The rows are distinct, since $a\notin I$ and $h\in I$. Each contribution is at most the number of marks in its row off column $j$. Their sum is at most $W\le m-N$. If $y=1$ use the distinct columns $\rho(a)$ and $l$ instead. Summing over the $m$ possible marks and all $\rho$ proves the assertion. Combining it with \eqref{basic} proves \eqref{middle}, since $(B-r)\le(B-r)^+$.

\subsection{When no line is full}
It remains in this range to prove \eqref{twoextra} when no line is full.
To prove this by induction write $q=2n-m$. Expose a row of maximum line degree $d$, transposing if needed. If $d=1$, the marks form a permutation. After relabelling, all $N$-cycles avoid it, giving $P\ge1/N$. If $d\ge m-n+1$, the union bound gives $NnP\ge(N-d)(n-m+d)\ge q$ by concavity on $[m-n+1,n]$. These cases include the base $n=2$.

Otherwise $2\le d\le m-n\le n-1$. Each of the $N-d$ allowed images leaves an $n\times n$ board without a full line and with $m'\le m-d<2(n-1)$ marks. Its avoidance probability is at least $(q+d-2)/(n(n-1))$ by induction if $m'\ge n$. For $m'<n$, use $1/n$ and $q+d-2\le n-2$. Multiplication by $(N-d)/N$ proves \eqref{twoextra}, since
\[
      (N-d)(q+d-2)-(n-1)q=(d-2)(m-n+1-d)\ge0 .
\]

\subsection{What to do with the unsuccessful changes}
Suppose $m\ge2n$. A permutation with one hit need not admit a change which removes it. Indeed the example in \S\ref{merge} has $P=0$. We shall change the permutation so as to \emph{increase} the number of hits.

Since $(n-1)E_1r\le(n-1)mP\le(nm-N)P$, \eqref{basic} gives
\begin{equation}\label{remainder}
                  -g(F)\le E_1(B-nr).
\end{equation}
Since the rectangle containing the $B$ marks has $xy$ squares and $x+y\le n+r$, we have
\[
 B-nr\le xy-nr\le (n+r)^2/4-nr=(n-r)^2/4.
\]
As $B-nr$ is integral, $-g(F)\le H_0 P_1$. We shall also prove
\begin{equation}\label{secondcount}
                     E_1\left[\frac{B}{r+1}\right]\le2(P_2+P_3).
\end{equation}

Consider one of the $B$ unsuccessful choices in \eqref{switch}. We have $a\ne h$, $\pi(a)\in J$, $h\in I$, and $(a,\pi(h))$ is marked. This time leave $i$ alone and interchange the images of $a$ and $h$. The resulting permutation $\sigma$ has hits at $i$ and $a$, and possibly also at $h$. Count the ways of doing this backwards, giving each way weight $1/(r+1)$.

If $\sigma$ has two hits there are two choices for $i$, after which $j=\sigma(i)$ and $a$ are determined. We must have $h\in I$ and $\sigma(h)\in J$. There are at most $r'=|\sigma(I)\cap J|$ choices of $h$, each determining $\pi$. One interchange changes the size of this intersection by at most one. Since $r+1\ge r'$, the sum of the weights for either choice of $i$ is at most one.

If $\sigma$ has three hits, join two of the three rows whenever interchanging their images removes both their hits. Row $h$ is joined to both the others. The interchange with $a$ undoes our last operation, and the one with $i$ succeeds since $h\in I$ and $\sigma(h)=\pi(a)\in J$. Unless we have a triangle, $h$ is thus determined, and there are at most two inverses, of total weight at most $2$. In a triangle we have also $a\in I$ and $\pi(h)=\sigma(a)\in J$. Consequently both $a$ and $h$ count towards $r$ in the original permutation, and the six possible inverses have total weight at most $6/3=2$. This proves \eqref{secondcount}.

We claim that $2(r+1)(B-nr)\le c_m B$. This is immediate for $B=0$ or $r=0$. Otherwise set $z=(m-N+r)/n$. By \eqref{rect}, $B\le nz$. Now $z\le n+2\le n(r+1)$ since $m\le N^2$. Consequently
\[
 z-2(r+1)(1-r/z)=\frac{(z-r-1)^2+r^2-1}{z}\ge\frac{r-1}{n}.
\]
Hence $2(r+1)(1-nr/B)\le 2(r+1)(1-r/z)\le z-(r-1)/n=(m-n)/n$, proving the claim. Dividing the claim by $2(r+1)$ and applying \eqref{remainder} and \eqref{secondcount}, we obtain $-g\le c_m(1-P_1)$ as well as $-g\le H_0P_1$, and hence $-g\le H_0 c_m/(H_0+c_m)$. This proves \eqref{late} and finishes the proof of Lemma~\ref{boardlemma}.\q

\section{Two further questions}
Long \cite{long} proved that $\mu(n)/n$ converges to a constant $c$. By \eqref{normal} the same is true of $\om(n)/n$. Thus the arithmetic means of the differences $\om(n+1)-\om(n)$ tend to $c$. Do the differences themselves tend to $c$?

For a fixed strategy with distinct starts the difference of two consecutive truncated means gives a tail probability. Taking the minimum separately at the two horizons can change the strategy. This leads to a second question. Suppose the players start at distinct locations and wish to maximize the probability of meeting by step $k$. Does this probability decrease with the number of locations? For $n\ge3$ and $k+1<2n$ it cannot increase on going from $n$ to $n+1$. We need only apply \eqref{early} and \eqref{middle} to the last set of marks. For longer games the example in \eqref{example} defeats this particular argument. What was useful in proving Theorem~\ref{main} was that a saving on an early step could be set against a loss on a later one. For a single deadline we have no such liberty.

\begingroup
\small
\renewcommand{\refname}{References}
\makeatletter
\renewcommand{\@biblabel}[1]{[#1]\hfill}
\makeatother

\endgroup
\end{document}